\documentclass[11pt,letterpaper]{amsart}
\usepackage[hmargin=1.18in,vmargin=1.01in,headheight=15pt]{geometry}
\usepackage[T1]{fontenc}
\usepackage{lmodern,mathtools,amssymb,amsthm,microtype}
\usepackage{xcolor}
\definecolor{ink}{HTML}{174862}
\usepackage[colorlinks=true,linkcolor=ink,citecolor=ink,urlcolor=ink,hypertexnames=false,pdfauthor={}]{hyperref}
\hypersetup{pdftitle={Sharp Moment-Free Stability of the Kac-Bernstein Theorem}}
\numberwithin{equation}{section}
\newtheorem{theorem}{Theorem}[section]
\newtheorem{lemma}[theorem]{Lemma}
\newtheorem{prop}[theorem]{Proposition}

\newcommand{\E}{\mathbb E}
\newcommand{\R}{\mathbb R}
\newcommand{\Z}{\mathbb Z}
\newcommand{\ind}{\mathbf 1}
\newcommand{\cL}{\mathcal L}
\newcommand{\dd}{\,d}
\DeclareMathOperator{\KL}{D}
\begin{document}
\title[Kac--Bernstein stability]{Sharp Moment-Free Stability of the Kac--Bernstein Theorem}
\date{Preprint, December 2026}
\begin{abstract}
Let \(S\) and \(D\) denote the sum and difference of independent
real random variables \(X_1,X_2\). We bound the Kolmogorov distances
of the laws of \(X_1,X_2\) to Gaussian laws of common variance by
\(C\epsilon\), where \(\epsilon\) is the variation norm of the
difference between the joint law of \((S,D)\) and the product of
its marginals. For identically distributed integer-valued random
variables, we measure the defect of independence conditional on
the common parity \(R\) of \(S\) and \(D\). If the common
characteristic function has modulus at most \(1/2\) on
\(\pi/2\le |t|\le\pi\), we obtain a linear bound for approximation
by a discrete Gaussian, uniform in the scale. Approximation by a
continuous Gaussian requires an additional term of order the
reciprocal scale. Both linear bounds and the corresponding bounds
of order \(\sqrt{I(S;D)}\) and \(\sqrt{I(S;D\mid R)}\) are sharp.
The proofs require no moment assumptions. They use an averaged
form of the Kac--Bernstein equation and Fourier inversion for
signed measures. At large lattice scales we determine the Gaussian
parameters by equating the characteristic functions at one frequency.
\end{abstract}
\maketitle

{\small\noindent AI use: This paper was written by GPT-6.3 Astra through interactive prompting by Roelof van Dijk. All mathematical novelty should be attributed to the LLM.\par}

\section{Main results and prior work}

Let \(X_1,X_2\) be independent real random variables and write
\[
             S=X_1+X_2,\qquad D=X_1-X_2 .
\]
If \(X_1,X_2\) are Gaussian, then \(S,D\) are jointly Gaussian with
\(\operatorname{Cov}(S,D)=\operatorname{Var}(X_1)-\operatorname{Var}(X_2)\).
Thus \(S,D\) are independent precisely when the variances agree.
Conversely, the Kac--Bernstein theorem asserts that independence
of \(S,D\) implies that \(X_1,X_2\) are Gaussian with
equal variances.

For integer-valued variables the inverse map
\[
             (z,w)\longmapsto ((z+w)/2,(z-w)/2)
\]
maps \((z,w)\in\Z^2\) into \(\Z^2\) precisely when \(z\) and \(w\)
have the same parity. We prove quantitative forms of the Gaussian
characterization under approximate independence of \(S,D\) on
\(\R\) and approximate conditional independence given parity on \(\Z\).

Write \(d_K(P,Q)=\sup_x|P((-\infty,x])-Q((-\infty,x])|\), identifying
random variables with their laws in this notation. We use the full
variation norm \(\|\nu\|_{\rm var}=\int d|\nu|\) and natural logarithms.
Set
\[
 \nu=\cL(S,D)-\cL(S)\otimes\cL(D),\qquad \epsilon=\|\nu\|_{\rm var}.
\]

\begin{theorem}[Stability on the real line]\label{real}
For any independent real random variables \(X_1,X_2\) there exist
\(\mu_1,\mu_2\in\R\) and \(\sigma\ge0\) such that
\[
       \max_{j=1,2} d_K(X_j,N(\mu_j,\sigma^2))
       \le C\epsilon\le C\sqrt{2I(S;D)} .
\]
Here \(N(\mu,0)\) denotes the point mass at \(\mu\). The constant
\(C\) is universal. Both exponents are optimal even when \(X_1,X_2\)
are identically distributed.
\end{theorem}

For integer-valued \(X_1,X_2\), let \(R=S\bmod 2=D\bmod 2\).
Since \(R\) is a function of each of \(S,D\), the chain rule gives
\[
       I(S;D)=H(R)+I(S;D\mid R).
\]
The reference measure for the conditional mutual information is
\begin{equation}\label{defect}
 \Pi=\sum_{r=0,1}w_r\,\cL(S\mid R=r)\otimes\cL(D\mid R=r),
 \qquad w_r=\Pr(R=r),
\end{equation}
omitting classes of zero probability. Write
\[
 \nu_0=\cL(S,D)-\Pi,\qquad \eta=\|\nu_0\|_{\rm var},\qquad
 \delta=I(S;D\mid R)=\KL(\cL(S,D)\Vert\Pi).
\]
Pinsker's inequality gives \(\eta\le\sqrt{2\delta}\) and the analogous
information bound in Theorem~\ref{real}.

The discrete Gaussian on \(\Z\) with location \(\mu\in\R\) and scale
\(s>0\) has mass function
\[
 G_{\mu,s}(x)=
 \frac{\exp(-(x-\mu)^2/(2s^2))}
      {\sum_{k\in\Z}\exp(-(k-\mu)^2/(2s^2))}.
\]
These are the real one-dimensional theta distributions of
Agostini and Am\'endola \cite[Section 2]{AA}. The parameters \(\mu,s\)
need not equal the mean and standard deviation, respectively.
If \(X_1,X_2\) have common law \(G_{\mu,s}\), the joint mass of
\((S,D)\) at \((z,w)\) is proportional to
\[
 \ind_{\{z\equiv w\bmod 2\}}
       \exp\bigl(-(z-2\mu)^2/(4s^2)\bigr)
       \exp\bigl(-w^2/(4s^2)\bigr).
\]
The factorization on each parity class gives \(\eta=0\) for every
\(\mu\in\R\) and \(s>0\).

\begin{theorem}[Stability on the integers conditional on parity]\label{integer}
Let \(X_1,X_2\) be independent with common law \(p\) on \(\Z\).
Suppose \(\phi(t)=\E e^{itX_1}\) satisfies
\begin{equation}\label{band}
            \rho=\sup_{\pi/2\le |t|\le\pi}|\phi(t)|\le\tfrac12 .
\end{equation}
There exist \(\mu\in\R\) and \(s>0\) for which
\begin{equation}\label{discrete}
             d_K(p,G_{\mu,s})\le C\eta\le C\sqrt{2\delta}.
\end{equation}
Let \(b\) be the first positive frequency with \(|\phi(b)|=1/2\)
and put \(\sigma=\sqrt{2\log 2}/b\). For some \(a\in\R\),
\begin{equation}\label{continuous}
             d_K(p,N(a,\sigma^2))\le C(\eta+\sigma^{-1}).
\end{equation}
The constants are universal. Both exponents in \eqref{discrete}
and the order of the correction in \eqref{continuous} are optimal.
\end{theorem}

Continuity of \(\phi\) and \eqref{band} imply \(0<b\le\pi/2\).
Even at \(\eta=0\), the Kolmogorov distance from \(p\) to any
continuous law is at least \(\tfrac12\sup_x p(x)\). For centred
discrete Gaussians this lower bound is of order \(1/\sigma\) as
\(\sigma\to\infty\). The bound in \eqref{discrete} remains linear
in \(\eta\) even when \(\eta=o(1/\sigma)\).

\subsection{The Kac--Bernstein equation on the integers}\label{exact}

In the coordinates \(S=2u+r,\ D=2v+r\), the matrices of joint
probabilities are
\[
                 M_r(u,v)=p(u+v+r)p(u-v).
\]
For \(w_r>0\), independence conditional on \(R=r\) is equivalent
to \(M_r\) having rank one. Under \eqref{band}, the rank-one
condition on \(M_0\) alone implies that \(p\) is a discrete Gaussian.
If \(p\) is strictly positive, the minor of \(M_0\) with rows
\(0,u\) and columns \(0,v\) gives, for \(f=p/p(0)\),
\[
             f(u+v)f(u-v)=f(u)^2 f(v) f(-v).
\]
Feldman \cite[Corollary 2.3]{Feldman} describes the positive solutions.
On \(\Z\), taking logarithms and setting \(v=1\) gives a constant
second difference for \(\log f\).

Satomi \cite[Theorem 1.1]{Satomi} classifies the pairs \(f_1,f_2\)
for which all minors of order two of the matrix
\((f_1(u+v)f_2(u-v))_{u,v\in\Z}\) vanish, allowing zeros.
Set \(f_1=f_2=p\). Cases (1), (2) and (5) are excluded because
the supports coincide and are nonempty. Cases (3) and (4)
give a singleton support. In case
(6) the common support lies in the intersection of two three-term
progressions whose centres have opposite parities, hence has at most
two sites. In case (7) the common support is a coset of \(k\Z\)
with \(k\) odd. Averaging the two expressions for \(\log|f_j|\)
cancels the alternating terms. The remaining quadratic has negative
leading coefficient by summability.

For any \(k\ge2\) the character at
\[
                   t_k=2\pi\lfloor k/2\rfloor/k\in[\pi/2,\pi]
\]
is constant on each coset of \(k\Z\). A law supported on one such
coset has \(|\phi(t_k)|=1\), contrary to \eqref{band}. This excludes
singletons and two-point supports of diameter at least two as well.
A law on adjacent sites has \(|\phi(\pi/2)|\ge1/\sqrt2\).
It follows that \(k=1\) in case (7), giving \(G_{\mu,s}\).
The support restrictions are necessary. If \(X\) has a discrete
Gaussian law, the law of \(3X\) has zero defect because multiplication
by three preserves parity. Every law on \(\{0,1\}\) also has zero
defect, since \(D=0\) on the even class and \(S=1\) on the odd class.

The variation defect is comparable to a weighted sum of absolute
minors. Let \(P_r\) be the matrix of \(\Pi\) on class \(r\), of mass \(w_r\).
For \(w_r>0\) put
\[
 A_r=\sum_{u,v,u',v'\in\Z}
   |M_r(u,v)M_r(u',v')-M_r(u,v')M_r(u',v)|.
\]
Summing the signed minor in \(u',v'\) gives \(w_r(M_r-P_r)(u,v)\).
Conversely, subtract the corresponding vanishing minor of \(P_r\)
and expand each product difference by changing one factor at a
time. Each of the four resulting terms has \(\ell^1\) norm at
most \(w_r\|M_r-P_r\|_1\). Consequently
\begin{equation}\label{minors}
                 \eta\le\sum_{r:w_r>0} A_r/w_r\le4\eta .
\end{equation}
Combining \eqref{minors} with Theorem~\ref{integer} gives a linear
bound on \(d_K(p,G_{\mu,s})\) in terms of the weighted sum of
absolute minors, without a lower bound on individual masses.

\subsection{Characterization and stability on the real line}

Kac \cite{Kac} assumed independence of rotated coordinates for every
angle. In the symmetric case the angles \(\pi/4\) and \(3\pi/4\)
used in his argument both yield the sum and difference criterion
up to scaling and signs \cite[Section 3]{QS}. Bernstein
\cite{Bernstein} stated the criterion for inputs with equal finite
variances. He obtained constant second differences by taking
logarithms of positive densities. Gabovich \cite[p.~13]{Gabovich}
explained how smoothing both inputs with independent Gaussians of
equal variance removes the density assumption. Gnedenko
\cite{Gnedenko} studied independence in two coordinate systems by
characteristic functions. Ryu and Kim \cite[Section 3]{RK} give a
finite-variance proof using equality in the entropy power inequality.

Earlier stability estimates differ both in the measure of dependence
and in the distance to the Gaussian family. Define the rectangular
discrepancy by
\[
     \epsilon_{\rm rect}=\sup_{z,w}
               |\nu((-\infty,z]\times(-\infty,w])|\le\epsilon/2 .
\]
Under moment assumptions above order two, Hoang Huu Nhu
\cite[Theorem 2]{Nhu} obtained a Kolmogorov estimate of order
\((\log(1/\epsilon_{\rm rect}))^{-1/2}\), with a moment-dependent
constant and fitted variance equal to the average input variance.
Gabovich \cite{Gabovich} allowed errors in both independence
conditions and used the L\'evy metric. For identical input laws,
Janu\v{s}kevi\v{c}ius \cite[p.~606]{Jan} announced a moment-free
Kolmogorov estimate of order \(\epsilon_{\rm rect}^{1/3}\) up to
logarithms, with a separate square-root estimate for approximation
by a point mass.

Klebanov and Janu\v{s}kevi\v{c}ius \cite[Theorem 1]{KJ} proved sharp
linear stability when both errors are measured by uniform distance
between characteristic functions. They also treated a weak metric
with a frequency cutoff \cite{KJweak}. Mahvari and Kramer
\cite[Theorems 9 and 10]{MK} obtained local and global bounds for
vector characteristic functions with a common fitted covariance.
The global dependence error in this setting is
\(\|\widehat\nu\|_\infty\le\epsilon\). Theorem~\ref{real} uses the
variation norm of \(\nu\), which dominates this Fourier discrepancy,
to obtain a linear bound in Kolmogorov distance for arbitrary
independent \(X_1,X_2\).

\subsection{Averaging and the linear stability bound}

In Fourier inversion, integrating a uniform error bound
\(\epsilon\) against \(dt/t\) on \([1,1/\epsilon]\) gives
\(\epsilon\log(1/\epsilon)\). To avoid this logarithmic factor,
we retain the signed measure \(\nu\) in the functional equation.
With \(\phi_j(t)=\E e^{itX_j}\), independence gives
\begin{equation}\label{functional}
 \phi_1(u+v)\phi_2(u-v)
 =\phi_1(u)\phi_2(u)\phi_1(v)\phi_2(-v)+\widehat\nu(u,v).
\end{equation}
For fixed \(u+v\), average in \(u-v\) against a smooth, compactly
supported even probability density. The average of \(\widehat\nu\)
is the Fourier transform of a real signed measure of variation
at most \(\epsilon\). In the
expansion of the product about the Gaussian characteristic
functions, the same averaging regularizes each first-order term.
Only the quadratic remainder contributes a logarithmic factor,
giving an error of order \(\epsilon^2\log(1/\epsilon)\).

Section~\ref{inversion} establishes the inversion and averaging
estimates. Section~\ref{normalization} applies them on the real line.
On the integers, conditioning on parity introduces frequencies
shifted by \(\pi\). Sections~\ref{parity} and \ref{large} estimate
these terms by comparing the functional equations for \(p\) and
a discrete Gaussian at large scales. Section~\ref{bounded} proves
a variation bound at bounded scales. Section~\ref{sharp} establishes
optimality. Throughout, \(C,c>0\) denote absolute constants
that may change from line to line.

\section{Fourier inversion and Kolmogorov distance}\label{inversion}

We use the convention \(\widehat\lambda(t)=\int e^{itx}\lambda(dx)\).
The inversion estimate separates the transform of a signed measure
from a differentiable term and a uniformly small remainder.
For measures on a common lattice, inversion over a full period
eliminates the error due to smoothing.

\begin{lemma}[Fourier inversion with a signed measure]\label{invert}
Let \(f,g\) be the characteristic functions of \(P,Q\) on \(\R\),
where \(\int x^2 Q(dx)\le A\) and \(A\ge1\). Take
\(0<\tau<1/2\) and \(1\le T\le1/\tau\). Suppose on \([-T,T]\)
that
\begin{equation}\label{split}
 h=f-g=\widehat\lambda+L+B,\qquad
 \|\lambda\|_{\rm var}\le A\tau,\qquad \|B\|_\infty\le A\tau^2 ,
\end{equation}
where \(\lambda\) is a real signed measure, \(L(0)\) is real and
\[
 \|L\|_{C^1[-1,1]}\le A\tau,\qquad
 |L(t)|\le A\tau e^{-t^2/A}\quad(1\le |t|\le T).
\]
Then \(d_K(P,Q)\le C_A\tau\) under either of the following conditions.
\begin{enumerate}
\item \(T=1/\tau\) and \(Q(J)\le A(|J|+\tau)\) for every interval \(J\).
\item \(P,Q\) are supported on a common translate of \((\pi/T)\Z\).
\end{enumerate}
\end{lemma}

\begin{proof}
For an even real weight \(W\) whose supremum norm and total variation
on \([0,T]\) are at most \(4\), we first prove
\begin{equation}\label{integral}
 \sup_x\left|\int_{-T}^T W(t)e^{-itx}\frac{h(t)}{it}\dd t\right|
       \le C_A\tau ,
\end{equation}
where the integral is a symmetric limit. For \(0<a<b\le T\),
\[
 \int_{a<|t|<b}W(t)\frac{e^{it(y-x)}}{it}\dd t
       =2\int_a^b W(t)\frac{\sin(t(y-x))}{t}\dd t .
\]
The right-hand side is uniformly bounded in \(a,b,x,y\).
For \(W=1\) this follows from boundedness of the sine integral,
by integration by parts on \([1,\infty)\). Integration by parts
against \(W\) gives the general bound.

On \(\tau^2<|t|\le T\), integrate this kernel against \(\lambda\).
Its contribution is \(O_A(\tau)\), as is that of the constant
\(L(0)\) on \(\tau^2<|t|\le1\). On this interval the derivative
bound gives \(|L(t)-L(0)|\le A\tau|t|\). For \(1<|t|\le T\)
the Gaussian decay of \(L\) gives an integral of order \(O_A(\tau)\).
The contribution of \(B\) on the truncated range is at most
\(2A\|W\|_\infty\tau^2\log(T/\tau^2)\).

For \(|t|\le\tau^2\) we estimate \(h\) directly. By \eqref{split},
\(\sup_{[-T,T]}|h|\le C_A\tau\). For \(X\sim P\) and \(R\ge2\),
averaging \(1-\Re f(t)\) on \([-2/R,2/R]\) gives
\[
 \Pr(|X|\ge R)\le 2\E[1-\operatorname{sinc}(2X/R)]
        \le C_A(R^{-2}+\tau),
\]
where \(\operatorname{sinc}(z)=\sin(z)/z\) and
\(\operatorname{sinc}(0)=1\). Indeed \(1-\Re g(t)\le At^2/2\).
In the integral over \(|t|\le\tau^2\), write \(h=(f-1)-(g-1)\).
For fixed \(y\) the integral with numerator
\(e^{ity}-1\) is bounded by
\[
                      C\min(1,\tau^2|y|).
\]
The two bounds follow respectively from the sine integral and
\(|e^{ity}-1|\le |ty|\). They hold for every symmetric truncation,
so bounded convergence justifies the limit. Taking
\(R=2\tau^{-1/2}\) in the tail bound for \(P\) and using the second
moment for \(Q\) gives \eqref{integral}.

In case (1) use \(W(t)=(1-|t|/T)_+\), the transform of the density
\[
                  k_T(y)=\frac{T(1-\cos(Ty))}{\pi(Ty)^2}.
\]
Write \(H=F_P-F_Q\). Integrating the inversion formula for \(k_T\)
from \(x\) to \(x-y\) and then against \((P-Q)(dy)\) gives
\[
 (H*k_T)(x)=-\frac1{2\pi}\int_{-T}^T
                    W(t)e^{-itx}\frac{h(t)}{it}\dd t .
\]
The bounded sine integrals justify the interchange by truncation.
Choose \(d>0\) so that \(k_T\) assigns mass less than \(1/4\) to
\(|y|>d/T\). Put \(M=\|H\|_\infty\). If \(H(x)>M-\zeta\), then
for \(|y|\le d/T\),
\[
 H(x+d/T-y)\ge M-\zeta-Q([x,x+2d/T])
                \ge M-\zeta-C_A\tau .
\]
For \(|y|>d/T\) we have \(H\ge-M\). If \(H(x)<-M+\zeta\),
the corresponding upper bound follows by evaluating the convolution
at \(x-d/T\). Letting \(\zeta\downarrow0\) gives
\(\|H*k_T\|_\infty\ge M/2-C_A\tau\), proving the claim.

In case (2) put \(\Delta=\pi/T\). On consecutive sites
\(x_j=x_0+j\Delta\), Fourier inversion and a geometric sum give
\[
 \sum_{j=0}^N(P-Q)\{x_j\}
 =\frac1{2\pi}\int_{-T}^T
  \frac{h(t)}{it}\frac{\Delta t/2}{\sin(\Delta t/2)}
  \left(e^{-it(x_0-\Delta/2)}-e^{-it(x_N+\Delta/2)}\right)\dd t .
\]
The weight increases from \(1\) to \(\pi/2\) on \([0,T]\).
Use \eqref{integral} at both endpoints. Letting the left endpoint
tend to \(-\infty\) with the right endpoint fixed proves the result.
\end{proof}

\subsection{Averaging the functional equation}\label{averaging}

Let \(w\) be a fixed even smooth probability density supported
on \([-1,1]\). Write \(\langle F\rangle=\int F(t)w(t)\dd t\) and set
\[
                u=(s+t)/2,\qquad v=(s-t)/2 .
\]
In \eqref{functional} the left side becomes
\(\phi_1(s)\phi_2(t)\). On the right, for any real signed measure
\(\xi\) on \(\R^2\),
\begin{equation}\label{push}
 \big\langle\widehat\xi(u,v)\big\rangle
 =\int e^{is(z_1+z_2)/2}
       \widehat w((z_1-z_2)/2)\,\xi(dz_1,dz_2).
\end{equation}
This is the Fourier transform of a real signed measure obtained by weighting
\(\xi\) and projecting onto \((z_1+z_2)/2\). Its variation is at most
\(\|\xi\|_{\rm var}\), since \(\widehat w\) is real and bounded by one.

The following estimate for the product in \eqref{functional}
requires differentiability only of the reference functions \(g_j\).
The perturbations \(h_j\) need not be differentiable at zero.

\begin{lemma}[Averaged products]\label{product}
Let \(z_1=u,z_2=u,z_3=v,z_4=-v\), with \(T,A\ge1\) and
\(0<\tau<1/2\).
On \(|z|\le(T+1)/2\), let \(f_j=g_j+h_j\), \(1\le j\le4\),
be continuous functions with conjugate symmetry satisfying
\begin{equation}\label{envelope}
 |h_j(z)|\le A\tau,\qquad |g_j(z)|\le A e^{-z^2/A},\qquad
 \|g_j\|_{C^1[-1,1]}\le A .
\end{equation}
For real \(\alpha,\beta\) with
\(|\alpha|+|\beta|\le A\), \(|\alpha-\beta|\le A\tau\), the function
\[
  \left\langle\alpha\prod_{j=1}^4 f_j(z_j)
                  -\beta\prod_{j=1}^4 g_j(z_j)\right\rangle
       \qquad (|s|\le T)
\]
admits a decomposition \(L+B\) satisfying the bounds of
Lemma~\ref{invert} with \(A\) replaced by a constant depending
only on \(A\).
\end{lemma}
\begin{proof}
Let \(L\) be the average of \((\alpha-\beta)\prod g_j\) and the
four terms linear in the \(h_j\). The remaining terms contain at
least two perturbations and are uniformly \(O_A(\tau^2)\).
Each term defining \(L\) contains a reference factor at \(u\)
and one at \(v\) or \(-v\). By \eqref{envelope} and
\(u^2+v^2=(s^2+t^2)/2\), its average is \(O_A(\tau e^{-c_A s^2})\).

For example, the coefficient of \(\alpha\) in the term linear
in \(h_1\) is
\[
       2\int h_1(z)w(2z-s)g_2(z)g_3(s-z)g_4(z-s)\dd z .
\]
When \(|s|\le1\) all arguments on the support lie in \([-1,1]\).
The derivative in \(s\) is therefore \(O_A(\tau)\), since it acts
only on \(w,g_3,g_4\). The same substitution applies to \(h_2\).
For \(h_3,h_4\)
take \(z=v,-v\), respectively. In each case the absolute Jacobian
is two and the other arguments are affine with slopes of modulus
at most one. The term \((\alpha-\beta)\prod g_j\) can be
differentiated directly. At \(s=0\) reflection in \(t\) conjugates the integrand,
so \(L(0)\) is real.
\end{proof}

\section{Gaussian approximation with a common variance}\label{normalization}

The diagonal identities from \eqref{functional} determine the
scale without moment assumptions. We use the comparisons of Klebanov and
Janu\v{s}kevi\v{c}ius \cite[equations (4)--(7) and (13)--(20)]{KJ}
and their normalization at modulus \(1/2\) in \cite[Section 1]{KJweak}.
In Section~\ref{large} we also apply the following interpolation
estimate to two lattice characteristic functions that agree at
the endpoints of an interval.

\begin{lemma}[Endpoint interpolation]\label{local}
On \([-b,b]\), \(b>0\), let \(H\) be continuous and even, \(H(0)=0\),
and let \(\theta\) be continuous and odd. Whenever
\(u,v,u+v,u-v\in[-b,b]\), suppose
\[
 \begin{aligned}
 |H(u+v)+H(u-v)-2H(u)-2H(v)|&\le e,\\
 |\theta(u+v)+\theta(u-v)-2\theta(u)|&\le e .
 \end{aligned}
\]
The respective bounds are
\[
 \sup_{|t|\le b}|H(t)-H(b)t^2/b^2|\le3e,\qquad
 \sup_{|t|\le b}|\theta(t)-\theta(b)t/b|\le e .
\]
\end{lemma}
\begin{proof}
Subtract the indicated polynomial in each equation. The residual
vanishes at \(0,b\). Let \(M\) denote its maximum absolute value
on \([0,b]\). For the even residual, taking \(u=v=t\) gives the
bound \((M+e)/4\) on \([0,b/2]\). If the maximum occurs at
\(t\in[b/2,b]\), the substitution \(u=t,v=b-t\) gives
\[
                  2M\le M+2(M+e)/4+e .
\]
Either choice gives \(M\le3e\). For the odd residual the same
two substitutions at a maximizing point both give \(2M\le M+e\).
\end{proof}

\begin{prop}\label{normalize}
For sufficiently small \(\epsilon\), either each of \(X_1,X_2\) has an
atom of mass at least \(1-C\epsilon\), or there are locations
\(\mu_1,\mu_2\) and a single \(\sigma>0\) for which
\[
 \max_{j=1,2}\sup_{t\in\R}
 \left|\E e^{it(X_j-\mu_j)/\sigma}-e^{-t^2/2}\right|\le C\epsilon .
\]
\end{prop}
\begin{proof}
Taking \(v=u\) and \(v=-u\) in \eqref{functional} gives
\begin{equation}\label{doubling}
 \left|\phi_j(2u)-\phi_j(u)^2|\phi_{3-j}(u)|^2\right|
                \le\epsilon,\qquad j=1,2 .
\end{equation}
Both moduli at \(2u\) are within \(\epsilon\) of
\(|\phi_1(u)\phi_2(u)|^2\). In particular
\(\big||\phi_1|-|\phi_2|\big|\le2\epsilon\) everywhere.

Let \(b\) be the least positive frequency at which either modulus
equals \(1/2\). If no such frequency exists, fix \(b>0\) arbitrarily.
On the domain of
Lemma~\ref{local}, take absolute values in \eqref{functional}
and replace \(|\phi_{3-j}|\) by \(|\phi_j|\) at each argument.
This changes the difference of products by at most \(6\epsilon\),
and each product is at least \(1/16\).
Thus \(H_j=-\log|\phi_j|\) satisfies the even equation with error
\(O(\epsilon)\). If both moduli exceed \(1/2\) everywhere, let
\(b\to\infty\). Since \(H_j(b)\le\log 2\), interpolation yields
\(|\phi_j(t)|^2\ge1-C\epsilon\) for all \(t\). For an independent
copy \(X'_j\), bounded convergence gives
\[
 \Pr(X_j=X'_j)=\lim_{U\to\infty}\frac1{2U}
                         \int_{-U}^U|\phi_j(t)|^2\dd t .
\]
This collision probability is bounded by the mass of the largest atom.

If either modulus equals \(1/2\) at \(b\), then
\(H_j(b)=\log 2+O(\epsilon)\) for both \(j\).
Let \(\theta_j\) be the continuous arguments vanishing at zero.
Taking arguments in \eqref{functional} gives
\[
 \theta_1(u+v)+\theta_2(u-v)
 =\theta_1(u)+\theta_2(u)+\theta_1(v)-\theta_2(v)+O(\epsilon).
\]
The estimate holds initially modulo \(2\pi\). The discrepancy is
continuous on the connected set \(|u|+|v|\le b\) and vanishes at
the origin, so the same estimate holds in \(\R\).
Adding the relation at \((v,u)\) cancels the terms in \(\theta_2\) and
gives \(\theta_1(u+v)=\theta_1(u)+\theta_1(v)+O(\epsilon)\).
Exchanging \(X_1,X_2\) replaces \(D\) by \(-D\) and gives the same estimate
for \(\theta_2\). Summing at \(v,-v\) gives the odd equation.
Lemma~\ref{local} gives the quadratic and linear approximations
with parameters
\[
              \mu_j=\theta_j(b)/b,\qquad
              \sigma=\sqrt{2\log 2}/b .
\]

Replacing \(X_j\) by \((X_j-\mu_j)/\sigma\) induces separate
invertible affine transformations of \(S,D\) and preserves
\(\epsilon\). Thus \eqref{doubling} holds in the new coordinates,
and the normalized characteristic functions differ from
\(g(t)=e^{-t^2/2}\) by \(O(\epsilon)\) for \(|t|\le
v_0=\sqrt{2\log 2}\). If \(E(u)\) is the larger of the two
absolute errors at \(u\), \eqref{doubling} gives
\(E(2u)\le4E(u)+\epsilon\). This extends the estimate to
\(|t|\le2v_0\). For \(|u|\ge v_0\) we have \(g(u)\le1/2\).
Whenever \(E(u)\le0.1\), all four factors in each comparison
have modulus at most \(0.6\), and hence
\[
                E(2u)\le4(0.6)^3E(u)+\epsilon .
\]
Since \(4(0.6)^3<1\), induction on successive dyadic intervals
gives \(E(t)\le C\epsilon\) uniformly for sufficiently small \(\epsilon\).
\end{proof}

\begin{proof}[Proof of the estimate in Theorem~\ref{real}]
Since \(d_K\le1\), it suffices to consider small \(\epsilon\).
In the first case of Proposition~\ref{normalize}, take point masses
at the largest atoms of the two laws. Otherwise use the
coordinates of Proposition~\ref{normalize}, keeping the notation
\(\phi_j,\nu\) for the corresponding transforms and defect. If
\(\epsilon=0\) the transforms already agree. For \(\epsilon>0\)
put \(T=1/\epsilon\), \(c_1=\langle\phi_2(t)\rangle\) and
\(c_0=\langle g(t)\rangle\). Both averages are real and
\(c_1=c_0+O(\epsilon)\), with \(c_0\ge e^{-1/2}\).

Subtract the identity for \(g\) from \eqref{functional} and average
as in Section~\ref{averaging}. Since \(g(u)^2g(v)^2=g(s)g(t)\),
\[
 \begin{aligned}
 c_1(\phi_1(s)-g(s))
   &=\langle\widehat\nu(u,v)\rangle+(c_0-c_1)g(s)\\
   &\quad+\langle\phi_1(u)\phi_2(u)\phi_1(v)\phi_2(-v)
                       -g(u)^2g(v)^2\rangle .
 \end{aligned}
\]
The first term has the form \eqref{push}, the second satisfies
the bounds on \(L\), and the third admits the decomposition of
Lemma~\ref{product}.
Dividing by \(c_1\) gives \eqref{split} with \(\tau=\epsilon\).
The standard Gaussian has bounded density, so Lemma~\ref{invert}(1)
gives the claimed Kolmogorov bound for \(X_1\). Interchanging
\(X_1,X_2\) gives the bound for \(X_2\) with the same \(\sigma\).
\end{proof}

\section{The Fourier equation conditional on parity}\label{parity}

Under the hypotheses of Theorem~\ref{integer}, the characteristic
functions of \(S,D\) are \(\phi(u)^2,|\phi(v)|^2\), respectively.
Restriction to a parity class introduces a frequency shift of
\(\pi\) in each transform. Write
\[
 \begin{array}{lll}
 a=\phi(u)^2, & A=\phi(u+\pi)^2, & c=\phi(\pi),\\
 d=|\phi(v)|^2, & B=|\phi(v+\pi)|^2. &
 \end{array}
\]
The real number \(c\) determines the two class probabilities
\((1\pm c^2)/2\). The restrictions of the two marginal measures
have transforms \((a\pm A)/2\) and \((d\pm B)/2\). Multiplying
within each class and dividing by its probability in \eqref{defect}
gives
\begin{equation}\label{filter}
 \phi(u+v)\phi(u-v)
 =\frac{ad+AB-c^2(aB+Ad)}{1-c^4}+\widehat\nu_0(u,v).
\end{equation}
The difference between the fraction in \eqref{filter} and \(ad\)
factors as
\begin{equation}\label{correction}
             E_\phi(u,v)=\frac{(A-c^2a)(B-c^2d)}{1-c^4}.
\end{equation}
For \(|u|,|v|\le\pi/2\), both numerator factors are at most
\(2\rho^2\) in modulus. This factorization gives a bound of order
\(\rho^4\) for the correction and a cubic dependence on the
high-frequency bound in the comparison estimate \eqref{lipschitz}.

\begin{lemma}\label{bands}
If \(b\le\pi/4\) and \(\eta\le10^{-3}\), then
\[
 \sup_{b\le |z|\le2b}|\phi(z)|\le0.64,\qquad
 \sup_{2b\le |z|\le\pi}|\phi(z)|\le1/4,\qquad
 \rho\le 2\eta+Cb .
\]
\end{lemma}
\begin{proof}
At \(u=v=\pi/2\), periodicity gives \(A=\overline a\), \(B=d\),
so \eqref{filter} yields
\[
                 |c|\le 2\rho^4/(1+c^2)+\eta\le0.126 .
\]
For \(z\in[b,2b]\), set \(u=b\) and \(v=z-b\). The left-hand side
is \(\phi(z)\phi(2b-z)\), with \(|\phi(2b-z)|\ge1/2\).
On the right-hand side,
\(|a|=1/4\) and \(|A|,B\le1/4\). It follows that
\[
 |\phi(z)|\le2\left(\eta+
 \frac{1/4+1/16+0.126^2(1/16+1/4)}{1-0.126^4}\right)<0.64 .
\]
For \(2b\le z\le\pi\) use \(u=v=z/2\). If
\(|\phi(z/2)|\le0.64\), then
\[
 |\phi(z)|\le\eta+
 \frac{0.64^4+1/16+2\cdot0.126^2\cdot0.64^2/4}{1-0.126^4}<1/4 .
\]
This proves the second estimate by successive doubling.

To estimate the shifted and unshifted terms simultaneously, put
\(J=\lfloor\log_2(\pi/(2b))\rfloor\) and
\(M_j=\sup_{2^jb\le z\le\pi}|\phi(z)|\).
For \(1\le j<J\) and \(2^{j+1}b\le z\le\pi\), both \(z/2\)
and \(\pi-z/2\) lie in the range defining \(M_j\). The diagonal
estimate now gives
\[
               M_{j+1}\le\eta+3M_j^4\le\eta+M_j/2 ,
\]
using \(M_j\le1/4\). Since \(2^{-J}\le4b/\pi\) and
\(\rho\le M_J\), iteration proves the last assertion.
\end{proof}

For fixed \(b>0\), the bound \(O((\eta+b)^4)\) for \(E_\phi\)
does not tend to zero with \(\eta\). The proof of \eqref{discrete}
therefore estimates the difference of the corrections for \(p\)
and a discrete Gaussian satisfying the exact parity equation.

\section{Discrete Gaussian approximation at large scales}\label{large}

\subsection{Determination of the parameters at a single frequency}

Let \(\theta\) be the continuous argument of \(\phi\) on \([-b,b]\)
with \(\theta(0)=0\), and set
\[
             a_0=\theta(b)/b,\qquad v_0=\sigma b=\sqrt{2\log 2}.
\]
The characteristic function of \(N(a_0,\sigma^2)\) equals
\(\phi(b)\) at \(b\). Restriction of the density to \(\Z\) followed
by normalization need not preserve this equality. The next lemma
restores it by an exponentially small change in the normalized
location and scale.

\begin{lemma}\label{fit}
For all sufficiently small \(b>0\) there is a discrete Gaussian
\(G_{\mu,s}\) whose characteristic function \(\gamma\) satisfies
\[
 \gamma(b)=\phi(b),\qquad
 |\mu-a_0|/\sigma+|s/\sigma-1|\le C e^{-c\sigma^2}.
\]
The continuous arguments of \(\gamma\) and \(\phi\) that vanish
at zero agree at \(b\).
\end{lemma}
\begin{proof}
The characteristic function is a theta quotient
\cite[Proposition 4.1]{AA}. Applying Poisson summation to the
numerator and normalizing at zero gives
\begin{equation}\label{poisson}
 \gamma(t)=
 \frac{\sum_{j\in\Z}\exp(i\mu(t-2\pi j)-s^2(t-2\pi j)^2/2)}
      {\sum_{j\in\Z}\exp(-2\pi i j\mu-2\pi^2s^2j^2)} .
\end{equation}
Write \(\mu=a_0+\sigma x,\ s=\sigma y\). For
\(|x|,|y-1|\le1/10\) we obtain
\[
 F(x,y):=e^{-ia_0 b}\gamma(b)
           =e^{iv_0x-v_0^2y^2/2}+O(e^{-c\sigma^2})
\]
in \(C^1\), uniformly in \(a_0\). Indeed, after removal of the
phase, each summand with \(j\ne0\) and its first derivatives are bounded
by \(Ce^{-c\sigma^2j^2}\) times a fixed polynomial in \(\sigma|j|\).
The leading term at \((0,1)\) is \(1/2\) and its real derivative
\(M\) has columns \(iv_0/2,-v_0^2/2\). These span \(\mathbb C\)
over \(\R\). On a sufficiently small fixed ball about \((0,1)\)
the map \(z\mapsto z-M^{-1}(F(z)-1/2)\) has derivative norm at
most \(1/2\) for large \(\sigma\). Its displacement at the centre
is \(O(e^{-c\sigma^2})\), so it maps the closed ball into itself.
Its fixed point gives the claimed bounds.

For these parameters, \eqref{poisson} gives
\(\Re(e^{-ia_0t}\gamma(t))>0\) throughout \([0,b]\).
Since \(e^{-ia_0b}\gamma(b)=1/2\), the continuous argument of
the centred transform vanishes at both endpoints. Thus the
continuous argument of \(\gamma\) at \(b\) is \(a_0b\).
\end{proof}

\subsection{Uniform comparison of characteristic functions}

\begin{prop}\label{fourier-lattice}
For sufficiently small \(b,\eta\) the law in Lemma~\ref{fit} satisfies
\[
                \Delta_0:=\sup_{t\in\R}|\phi(t)-\gamma(t)|\le C\eta .
\]
\end{prop}
\begin{proof}
Let \(q\) be the larger of the suprema of \(|\phi|,|\gamma|\)
on the band in \eqref{band}. By Lemma~\ref{bands} and
\eqref{poisson}, \(q\to0\) as \(b,\eta\to0\). For central
frequencies \(|u|,|v|\le\pi/2\) the factorization gives
\begin{equation}\label{lipschitz}
        |E_\phi(u,v)-E_\gamma(u,v)|\le Cq^3\Delta_0 .
\end{equation}
Indeed, each numerator factor in \eqref{correction} has size
\(O(q^2)\) and changes by \(O(q\Delta_0)\), while the denominator
is bounded away from zero and changes by \(O(q^3\Delta_0)\).

Put \(e_*=\eta+q^3\Delta_0\) and
\(P_\phi(u,v)=\phi(u)^2|\phi(v)|^2\), with \(P_\gamma\) defined
likewise. On \(|u|+|v|\le b\), the definition of \(b\) and
\eqref{poisson} give \(|\phi|\ge1/2\) and \(|\gamma|\ge0.4\)
at \(u,v,u+v,u-v\). Dividing \eqref{filter} for the two laws
by \(P_\phi\) and \(P_\gamma\), respectively, gives the ratios
\[
 1+\frac{E_\phi+\widehat\nu_0}{P_\phi},\qquad
 1+\frac{E_\gamma}{P_\gamma}.
\]
Both ratios differ from one by \(O(q^4+\eta)\). Since
\(|P_\phi^{-1}-P_\gamma^{-1}|\le C\Delta_0\) and
\(|E_\gamma|\le Cq^4\), the contribution from the difference
of denominators is \(O(q^4\Delta_0)\). By \eqref{lipschitz} the
ratios, and hence their principal logarithms, differ by \(O(e_*)\).

Take continuous logarithms vanishing at zero and set
\(\ell=\log\phi-\log\gamma\) on \([-b,b]\). For each ratio the
difference of the logarithms of its numerator and denominator
equals its principal logarithm modulo \(2\pi i\). The discrepancy
vanishes at the origin and is continuous on the connected set
\(|u|+|v|\le b\). Subtracting the two identities gives
\[
 \ell(u+v)+\ell(u-v)-2\ell(u)-2\Re\ell(v)=O(e_*).
\]
The endpoint value \(\ell(b)\) vanishes by Lemma~\ref{fit}.
Lemma~\ref{local} applied to the even real part and odd imaginary
part gives \(\sup_{[-b,b]}|\ell|\le Ce_*\), hence the same bound
up to a constant for \(|\phi-\gamma|\).

For \(0\le z\le\pi\), subtract the two identities at \(u=v=z/2\).
Writing \(m=\max(|\phi(z/2)|,|\gamma(z/2)|)\), we obtain
\[
 |\phi(z)-\gamma(z)|
     \le 4m^3|\phi(z/2)-\gamma(z/2)|+Ce_* .
\]
For \(z\le4b\) two applications with \(m\le1\) suffice.
For \(4b\le z\le\pi\), Lemma~\ref{bands} and \eqref{poisson}
give \(m\le0.3\), since the modulus of the principal Gaussian
term at \(2b\) tends to \(1/16\) as \(b\to0\).
Since \(4(0.3)^3<1\), iteration up to \(\pi\)
and periodicity give
\[
                       \Delta_0\le C\eta+Cq^3\Delta_0 .
\]
For sufficiently small \(b,\eta\) we have \(Cq^3\le1/2\), which
gives the claimed bound.
\end{proof}

\subsection{Inversion on the common lattice}\label{lattice-inversion}

If \(\eta=0\), Proposition~\ref{fourier-lattice} gives equality
of the laws. For small positive \(\eta\) change coordinates to
\((X-a_0)/\sigma\) and put
\[
 \begin{aligned}
 f_j(z)&=e^{-ia_0z/\sigma}\phi(z/\sigma+j\pi),\\
 g_j(z)&=e^{-ia_0z/\sigma}\gamma(z/\sigma+j\pi),
             \qquad j=0,1 .
 \end{aligned}
\]
For \(j=1\) these are the transforms of the measures weighted by
\((-1)^X\) before centring and scaling. Thus both pairs have conjugate symmetry,
and \(\|f_j-g_j\|_\infty\le C\eta\).

In these coordinates the reference law has second moment \(O(1)\)
and largest atom \(O(1/\sigma)\). Indeed the normalizing sum is
at least \(c\sigma\) by restricting to \(|x-\mu|\le\sigma\).
For \(k\ge0\), the sites with \(k\sigma\le |x-\mu|<(k+1)\sigma\)
contribute at most \(C(1+k)^2e^{-ck^2}\) to the normalized second moment, by
Lemma~\ref{fit}. In particular the derivatives of both \(g_j\)
are bounded. The dual formula \eqref{poisson} gives
\[
 \begin{aligned}
 |g_0(z)|&\le C e^{-cz^2} &&(|z|\le\pi\sigma),\\
 |g_1(z)|&\le C e^{-cz^2} &&(|z|\le(\pi\sigma+1)/2).
 \end{aligned}
\]
For the second bound the distance of \(z/\sigma+\pi\) to \(2\pi\Z\)
is at least \(\pi/2-1/(2\sigma)\).

Set \(T=\min(1/\eta,\pi\sigma)\) and again let
\(u=(s+t)/2,\ v=(s-t)/2\), with \(|s|\le T,\ |t|\le1\).
In these formulas \(s\) denotes a frequency. Define
\[
 K(c)=\frac1{1-c^4}
       \begin{pmatrix}1&-c^2\\-c^2&1\end{pmatrix},
 \qquad
 \mathcal P_c(f)=\sum_{j,k=0}^1 K(c)_{jk}
                 f_j(u)^2 f_k(v) f_k(-v).
\]
Evaluating \eqref{filter} at \((u/\sigma,v/\sigma)\) and multiplying
by \(e^{-2ia_0u/\sigma}\) gives
\[
 f_0(s)f_0(t)=\mathcal P_{\phi(\pi)}(f)+\widehat\xi(u,v),
 \qquad
 g_0(s)g_0(t)=\mathcal P_{\gamma(\pi)}(g),
\]
where \(\xi\) is the image of \(\nu_0\) under
\((S,D)\mapsto((S-2a_0)/\sigma,D/\sigma)\). Thus
\(\|\xi\|_{\rm var}=\eta\). With \(c_f=\langle f_0(t)\rangle\)
and \(c_g=\langle g_0(t)\rangle\), subtraction and averaging yield
\[
 \begin{aligned}
 c_f(f_0(s)-g_0(s))
   &=\langle\widehat\xi(u,v)\rangle+(c_g-c_f)g_0(s)\\
   &\quad+\langle\mathcal P_{\phi(\pi)}(f)
                     -\mathcal P_{\gamma(\pi)}(g)\rangle .
 \end{aligned}
\]
As \(b\to0\), \(g_0(t)\to e^{-t^2/2}\) uniformly on \([-1,1]\).
Hence \(c_g\) and \(c_f=c_g+O(\eta)\) are real and bounded below
by a positive constant. Proposition~\ref{fourier-lattice} gives
\(K(\phi(\pi))-K(\gamma(\pi))=O(\eta)\) entrywise. The bounds above
give \eqref{envelope} on the required range, so Lemma~\ref{product}
applies to all four pairs of products. Together with \eqref{push}
this proves \eqref{split} with \(\tau=\eta\)
after division by \(c_f\).

If \(T=1/\eta\), the reference mass of an interval \(J\) is at
most \(C(1+\sigma|J|)/\sigma\le C'(|J|+\eta)\). If \(T=\pi\sigma\),
the two laws share the lattice \(-a_0/\sigma+\sigma^{-1}\Z\)
of spacing \(\pi/T\). The respective parts of Lemma~\ref{invert}
prove \eqref{discrete} in the large-scale range.

\section{Stability in variation at bounded scales}\label{bounded}

A positive lower bound on \(b\) gives a positive lower bound on
the largest atom of \(p\). This estimate yields compactness up to
translation as \(\eta\to0\) and a uniform tail bound for the
normalized difference between \(p\) and its Gaussian approximation.

\begin{prop}\label{compact}
For each \(b_0>0\), every law satisfying \eqref{band} with
\(b\ge b_0\) admits a discrete Gaussian \(q\) such that
\[
                        \|p-q\|_1\le C_{b_0}\eta .
\]
\end{prop}

\subsection{Midpoint and recurrence inequalities on the even parity class}

Let \(A_p,B_p\) be the mass functions of \(S,D\), respectively,
and let \(w_p=\Pr(R=0)\).
We have \(w_p\ge1/2\), and Parseval gives
\[
       B_p(0)=\sum_xp(x)^2
            =\frac1{2\pi}\int_{-\pi}^{\pi}|\phi(t)|^2\dd t
            \ge \frac{b_0}{4\pi}.
\]
After translating a largest atom to zero, we have
\(p(0)\ge\sum_x p(x)^2=B_p(0)\). The translation preserves
\(\eta\) and \(|\phi|\).

For \(x,y\) of the same parity compare the entries at
\((S,D)=(x+y,x-y)\) and \((x+y,0)\). The corresponding masses
of \(\Pi\) have a common factor \(A_p(x+y)/w_p\), and
\(B_p(x-y)\le B_p(0)\) by Cauchy--Schwarz. Thus
\begin{equation}\label{midpoint}
             p((x+y)/2)^2\ge p(x)p(y)-2\eta .
\end{equation}
For fixed even sum \(2x\), comparison of the entries at differences
\(2\) and \(0\), with \(r_p=B_p(2)/B_p(0)\le1\), gives
\begin{equation}\label{ratio}
         |p(x-1)p(x+1)-r_p p(x)^2|\le2\eta .
\end{equation}
Inequality \eqref{midpoint} constrains the superlevel sets of \(p\).
At zero defect, \eqref{ratio} reduces to a second-order recurrence.

\subsection{Compactness up to translation}

\begin{lemma}\label{tight}
Let \(p_n\) be probability mass functions on \(\Z\) satisfying
\eqref{band} with \(b_n\ge b_0\) and \(\eta_n\to0\). If each
\(p_n\) attains its maximum at zero, a subsequence converges in
\(\ell^1(\Z)\) to a discrete Gaussian.
\end{lemma}
\begin{proof}
Let \(p_n^\downarrow\) denote the decreasing rearrangement of the
atom masses, extended by zeros for finite supports. Pass to a
subsequence such that \(p_n^\downarrow(j)\to a_j\) for each
\(j\ge1\). We first prove \(\sum_j a_j=1\).

Fix \(\tau>0\) and let \(F=\{x:p(x)>\tau\}\), temporarily
suppressing \(n\). Write \(2\cdot F=\{2x:x\in F\}\).
The event \(D=0,\ S\notin 2\cdot F\) has probability
\(\sum_{x\notin F}p(x)^2\le\tau\). Its probability under \(\Pi\)
therefore satisfies
\[
 \frac{B_p(0)}{w_p}
       \sum_{\substack{z\ {\rm even}\\ z\notin 2\cdot F}}A_p(z)
                     \le\tau+\eta .
\]
Let \(E_N\) consist of the sites of the \(N\) largest atoms.
Conditional on \(X_1\), the probability of an even sum is at least
\(1/4\), since the input parity probabilities are
\((1\pm\phi(\pi))/2\). Conditional on \(X_2=y\), at most \(|F|\)
choices of \(X_1\) give a sum in \(2\cdot F\), and every atom
outside \(E_N\) has mass at most \(1/(N+1)\). Since \(|F|\le1/\tau\),
we obtain
\[
 \begin{aligned}
       \tfrac14 p(E_N^c)
       &\le \Pr(S\text{ even},\,S\notin 2\cdot F)
           +\Pr(X_1\notin E_N,\,S\in 2\cdot F)\\
       &\le (4\pi/b_0)(\tau+\eta)+\frac1{\tau(N+1)} .
 \end{aligned}
\]
For fixed \(N\), the left side converges to
\((1-\sum_{j=1}^N a_j)/4\). Letting \(N\to\infty\) and then
\(\tau\downarrow0\) gives \(\sum_j a_j=1\).

For any \(0<\zeta<1/20\), choose \(\tau>0\) distinct from every
\(a_j\) so that \(F_n=\{x:p_n(x)>\tau\}\) satisfies
\(p_n(F_n)>1-\zeta\) for large \(n\). The atom masses are uniformly
separated from \(\tau\) for such \(n\), since at most \(2/\tau\)
of them exceed \(\tau/2\). By \eqref{midpoint} and \(\eta_n\to0\),
each pair in \(F_n\) of the same parity has its midpoint in \(F_n\).
Consecutive sites must alternate in parity, and in any three
consecutive sites the middle one must be the midpoint of the
others. Thus \(F_n\) is a progression.

If \(F_n\) were a singleton or a progression of step \(k\ge2\),
the character at \(\pi\) or at \(t_k\) from
Section~\ref{exact}, respectively, would be constant on \(F_n\).
Its expectation would have modulus at least \(1-2\zeta>1/2\),
contrary to \eqref{band}. Hence \(F_n\) is an interval containing
zero with at most \(1/\tau\) sites. This proves tightness on \(\Z\)
and gives an \(\ell^1\) limit \(p_*\) along a further subsequence.

The transforms converge uniformly. Both output class probabilities
are at least \(3/8\) by \eqref{band}, so the formula for \(\Pi\)
is continuous in variation. Thus \(p_*\) satisfies \eqref{band}
with zero defect. We identify the limit using \eqref{midpoint}
and \eqref{ratio}. Every set \(\{x:p_*(x)>\tau\}\) with \(\tau>0\)
is closed under integer midpoints. At all sufficiently
low levels it is an interval by the same character argument.
The support is therefore an interval, with at least three sites
by \eqref{band}. Consequently \(r_{p_*}>0\), and \(r_{p_*}<1\)
by strict Cauchy--Schwarz, since a nonzero summable mass function
cannot be periodic with period two. Equation \eqref{ratio} forces
both neighbours of each positive site to be positive. On all of
\(\Z\) we obtain
\[
       \log p_*(x-1)+\log p_*(x+1)-2\log p_*(x)=\log r_{p_*}<0 .
\]
Summing twice proves that \(p_*\) is a discrete Gaussian.
\end{proof}

\subsection{Linearization of the recurrence}

\begin{proof}[Proof of Proposition~\ref{compact}]
For \(\eta=0\) the conclusion follows from Lemma~\ref{tight}
applied to the constant sequence after translation.
If the estimate failed, we could choose translated laws \(p_n\)
of positive defect at distance greater than \(n\eta_n\) from
every discrete Gaussian. Since the variation norm of the difference
of two probability measures is at most two, \(\eta_n\to0\).
By Lemma~\ref{tight} we may assume \(p_n\to p_*\)
in \(\ell^1\), where \(p_*\) is a discrete Gaussian.

For large \(n\), the masses of \(p_n\) at \(-1,0,1\) are positive.
Let \(Q_n\) be the quadratic interpolating \(\log p_n\) at these
sites. Its coefficients converge to those of \(\log p_*\), so its
leading coefficient is bounded above by a strictly negative constant.
Normalizing \(\exp Q_n\) gives a discrete Gaussian \(q_n\).
Dominated convergence with a summable Gaussian majorant gives
\(q_n\to p_*\) in \(\ell^1\). Define
\[
           t_n=\|p_n-q_n\|_1,\qquad h_n=(p_n-q_n)/t_n .
\]
Thus \(t_n\to0\), \(\eta_n/t_n\to0\) and \(\|h_n\|_1=1\).
We prove that the measures \(|h_n|\) are tight.

Write \(p=p_n,\ q=q_n,\ t=t_n\) and
\(U_R=\{(z,w):|z|>R,\ |w|>R\}\). We claim
\begin{equation}\label{tail}
 \|(\Pi_p-\Pi_q)|_{U_R}\|_{\rm var}
       \le Ct\big(\Pr_p(|D|>R)+\Pr_q(|S|>R)\big).
\end{equation}
To see this, restrict \(A_p,B_p,A_q,B_q\) to one parity class
and denote its probabilities by \(w,w'\). They are bounded
below uniformly for large \(n\), by convergence to \(p_*\).
On this class expand the difference as
\[
 \frac{(A_p-A_q)\otimes B_p}{w}
 +\frac{A_q\otimes(B_p-B_q)}{w}
 +\left(\frac1w-\frac1{w'}\right)A_q\otimes B_q .
\]
Each marginal difference has variation norm at most
\(\|p\otimes p-q\otimes q\|_1\le2t\), and
\(|1/w-1/w'|=O(t)\). On \(U_R\) the first term is bounded in
variation by \(Ct\Pr_p(|D|>R)\), and the other two by
\(Ct\Pr_q(|S|>R)\). Summation over the classes proves \eqref{tail}.

For \(|x|>R\), the unique preimage of \((x,x)\in U_R\) under
the sum and difference map is \((x,0)\). The difference of
the joint masses at \((x,x)\), divided by \(t\), is
\(p(0)h_n(x)+q(x)h_n(0)\).
Since \(q\) has zero defect, summing absolute values yields
\[
 p(0)\sum_{|x|>R}|h_n(x)|
 \le \frac{\eta_n}{t}+
     \frac{\|(\Pi_p-\Pi_q)|_{U_R}\|_{\rm var}}{t}
       + |h_n(0)|\sum_{|x|>R}q(x).
\]
Since \(p(0)\ge b_0/(4\pi)\), \eqref{tail} and convergence of
both laws imply
\[
        \lim_{R\to\infty}\limsup_{n\to\infty}
             \sum_{|x|>R}|h_n(x)|=0 .
\]
Thus a subsequence satisfies \(h_n\to h\) in \(\ell^1\), with
\(\|h\|_1=1\) and \(\sum_x h(x)=0\).

The denominator \(B_p(0)\) is bounded below, so \(r_p-r_q=O(t)\).
Take a further subsequence with \((r_p-r_q)/t\to\alpha\).
Subtract the exact recurrence for \(q\) from \eqref{ratio} for
\(p\), divide by \(t\) and pass to the limit at fixed \(x\).
Writing \(u(x)=h(x)/p_*(x)\) and using the recurrence for \(p_*\)
gives
\[
             u(x-1)+u(x+1)-2u(x)=\alpha/r_{p_*}.
\]
By interpolation the ratios \(p_n(x)/q_n(x)\) coincide at
\(-1,0,1\), and hence so do \(h_n(x)/q_n(x)\). Thus \(u\) has
equal values at those three sites. The second difference vanishes
at zero, so it vanishes everywhere. The affine function \(u\)
must be constant. Now \(\sum_x h(x)=0\) forces \(h=0\),
contradicting \(\|h\|_1=1\).
\end{proof}

\subsection{Continuous Gaussian approximation and the lattice correction}

\begin{proof}[Proof of the estimates in Theorem~\ref{integer}]
Fix a sufficiently small absolute \(b_0\) for Section~\ref{large}.
If \(b\ge b_0\), Proposition~\ref{compact} gives \eqref{discrete}
and \(\sigma^{-1}\ge b_0/\sqrt{2\log2}\) gives \eqref{continuous}
by increasing \(C\). For \(\eta\) bounded below by a positive
absolute constant, both estimates follow from \(d_K\le1\).
In the remaining range Section~\ref{lattice-inversion} proves
\eqref{discrete} for the discrete Gaussian of Lemma~\ref{fit}.

Let \(g\) denote the density of \(N(\mu,s^2)\). For every integer \(m\),
\[
 \left|\sum_{k\le m}g(k)-\int_{-\infty}^m g(x)\dd x\right|
 \le \sum_{k\le m}\int_{k-1}^k|g'(x)|\dd x\le C/s .
\]
The full normalizing sum is \(1+O(1/s)\), and any interval
of length at most one has Gaussian mass \(O(1/s)\). It follows
that \(d_K(G_{\mu,s},N(\mu,s^2))\le C/s\).
The normal distribution function has bounded derivative in
log scale, uniformly in its argument, since
\(\sup_x|x\Phi'(x)|<\infty\) for the standard normal distribution
function \(\Phi\). Lemma~\ref{fit} therefore gives
\[
 d_K(N(\mu,s^2),N(\mu,\sigma^2))
       \le C|\log(s/\sigma)|\le Ce^{-c\sigma^2}.
\]
The triangle inequality proves \eqref{continuous} with \(a=\mu\).
\end{proof}

\section{Optimality of the rates}\label{sharp}

Let \(q\) be a Gaussian law on \(\R\) or a discrete Gaussian law
on \(\Z\). For a measurable set \(E\), let \(X_1,X_2\) be independent
with common law
\[
             p_a=(1+a(\ind_E-q(E)))q .
\]
For \(|a|\le1/2\), Taylor expansion and centring give
\(\KL(p_a\Vert q)=O(a^2)\). The sum and difference map is injective,
so the relative entropy of the joint law of \((S,D)\) with respect
to its law under \(q\otimes q\) is \(2\KL(p_a\Vert q)\).
In the real case \(S,D\) are independent under \(q\otimes q\), and
the chain rule decomposes this quantity into the mutual information
and two marginal divergences. In the discrete case the chain rule
separates the divergence of the parity laws from the average of the
conditional divergences. Within each class the same decomposition
applies because the conditional reference law is a product.
Thus in the respective settings
\[
     I(S;D)\le2\KL(p_a\Vert q),\qquad
     I(S;D\mid R)\le2\KL(p_a\Vert q).
\]
Pinsker's inequality bounds the corresponding variation defects by
\(O(|a|)\). In each case we prove a lower bound of \(c|a|\)
for the Kolmogorov distance to the corresponding Gaussian family.

\subsection{Sharpness for Gaussian approximation on the real line}

On the line take \(q=N(0,1)\) and \(E=[-1,1]\). The distribution
function of \(p_a\) is \(\Phi+aF\), where
\[
       F(x)=q(E\cap(-\infty,x])-q(E)\Phi(x).
\]
The one-sided derivatives of \(F\) at \(1\) differ by \(\Phi'(1)>0\).
Suppose \(d_K(p_a,N(\mu_a,s_a^2))=o(|a|)\) along a sequence
of nonzero \(a\to0\). The standard deviation \(s_a\) must be positive,
since a point mass is at distance at least \(1/2\) from a continuous
law. Applying \(\Phi^{-1}\) to the Gaussian distribution function
at \(0\) and \(1\) gives
\[
      -\mu_a/s_a=O(|a|),\qquad (1-\mu_a)/s_a=1+O(|a|).
\]
Thus \(\mu_a/a\) and \((s_a-1)/a\) have finite subsequential limits
\(m,v\). A first-order expansion at each fixed \(x\) would give
\(F(x)=-(m+vx)\Phi'(x)\), contradicting the failure of
differentiability at \(1\). The infimum of the Kolmogorov distances
is therefore at least \(c|a|\), proving optimality
in Theorem~\ref{real}.

\subsection{Sharpness for discrete Gaussian approximation}

On \(\Z\) take \(E=\{0\}\) and \(q=G_{0,s}\) with \(s\) fixed
and sufficiently large that \(\sup_{\pi/2\le|t|\le\pi}|\widehat q(t)|<1/4\),
by \eqref{poisson}. Uniform convergence of the transforms as \(a\to0\)
implies \eqref{band} for small \(|a|\). For every discrete Gaussian
\(v\), the third difference of \(\log v\) vanishes. Exponentiating gives
\[
            J(v):=v(0)v(2)^3-v(1)^3v(3)=0 .
\]
For the perturbation,
\[
                 J(p_a)=a(1-aq(0))^3 q(0)q(2)^3 .
\]
Each mass changes by at most twice the Kolmogorov distance.
Since \(J\) is Lipschitz on the unit cube, the distance from
\(p_a\) to every discrete Gaussian is at least \(c|a|\). This
proves both optimal exponents in \eqref{discrete}.

\subsection{Optimal order of the lattice correction}

Let \(s\to\infty\) in the unperturbed law \(G_{0,s}\).
Its defect is zero. By \eqref{poisson} its transform at \(t/s\)
converges uniformly on compact sets to \(e^{-t^2/2}\), so
\(sb\to\sqrt{2\log2}\) and \(\sigma\sim s\). Its mass at zero
is asymptotic to \(1/(\sqrt{2\pi}s)\). The Kolmogorov distance to
any continuous law is at least \(G_{0,s}(0)/2\), proving that
the term of order \(\sigma^{-1}\) in \eqref{continuous} is optimal.

\begingroup\raggedright

\endgroup

\begin{thebibliography}{99}
\bibitem{AA} D. Agostini and C. Am\'endola,
\href{https://doi.org/10.1137/18M1164937}{\emph{Discrete Gaussian
distributions via theta functions}}, SIAM J. Appl. Algebra Geom.
\textbf{3} (2019), no.~1, 1--30.
\href{https://arxiv.org/abs/1801.02373}{arXiv:1801.02373}.

\bibitem{Bernstein} S. N. Bernstein,
\emph{On a property characterizing the law of Gauss} (Russian),
Trudy Leningrad. Politekhn. Inst. (1941), no.~3, 21--22.
Reprinted in \emph{Collected Works}, vol.~IV, Nauka, Moscow, 1964,
no.~29, 394--395.

\bibitem{Feldman} G. M. Feldman,
\href{https://doi.org/10.1007/s00010-021-00787-w}{\emph{The
Kac--Bernstein functional equation on Abelian groups}},
Aequationes Math. \textbf{95} (2021), 737--750.
We use the numbering of the preprint
\href{https://arxiv.org/abs/2102.01592}{arXiv:2102.01592}.

\bibitem{Gabovich} Yu. R. Gabovich,
\href{https://www.mathnet.ru/eng/dan36978}{\emph{On the stability of
the characterization of the normal distribution in S. N. Bernshtein's
theorem}} (Russian), Dokl. Akad. Nauk SSSR \textbf{205} (1972),
no.~1, 13--15.

\bibitem{Gnedenko} B. V. Gnedenko,
\href{https://www.mathnet.ru/eng/im3020}{\emph{On a theorem of
S. N. Bernshtein}} (Russian), Izv. Akad. Nauk SSSR Ser. Mat.
\textbf{12} (1948), no.~1, 97--100.

\bibitem{Jan} R. V. Janu\v{s}kevi\v{c}ius,
\href{https://www.mathnet.ru/eng/tvp2046}{\emph{On the almost
independence of the sum of random variables and their difference}}
(Russian), abstract, VIII Seminar on Stability Problems for Stochastic
Models, Teor. Veroyatnost. i Primenen. \textbf{30} (1985), no.~3, 606.

\bibitem{Kac} M. Kac,
\href{https://doi.org/10.2307/2371328}{\emph{On a characterization
of the normal distribution}}, Amer. J. Math. \textbf{61} (1939),
no.~3, 726--728.

\bibitem{KJ} L. B. Klebanov and R. V. Janu\v{s}kevi\v{c}ius,
\href{https://doi.org/10.1137/1130043}{\emph{Estimation of stability
in S. N. Bernshtein's theorem}}, Teor. Veroyatnost. i Primenen.
\textbf{30} (1985), no.~2, 358--360 (Russian).
English translation, Theory Probab. Appl. \textbf{30} (1986), 383--386.

\bibitem{KJweak} L. B. Klebanov and R. V. Janu\v{s}kevi\v{c}ius,
\href{https://doi.org/10.1007/BF00966741}{\emph{\(\varepsilon\)-Dependence
of \(X_1+X_2\) and \(X_1-X_2\)}}, Lithuanian Math. J.
\textbf{25} (1985), no.~3, 236--242.

\bibitem{MK} M. M. Mahvari and G. Kramer,
\href{https://doi.org/10.1109/TIT.2023.3293311}{\emph{Stability of
Bernstein's theorem and soft doubling for vector Gaussian channels}},
IEEE Trans. Inform. Theory \textbf{69} (2023), no.~10, 6231--6250.
\href{https://arxiv.org/abs/2212.04484v2}{arXiv:2212.04484v2}.

\bibitem{Nhu} Hoang Huu Nhu,
\href{https://doi.org/10.1137/1113033}{\emph{On the stability of
certain characterizations of a normal population}},
Teor. Veroyatnost. i Primenen. \textbf{13} (1968), no.~2,
308--314 (Russian). English translation, Theory Probab. Appl.
\textbf{13} (1968), 299--304.

\bibitem{QS} M. P. Quine and E. Seneta,
\href{https://math.uni.wroc.pl/~pms/files/19.2/Article/19.2.14.pdf}{\emph{The
generalization of the Kac--Bernstein theorem}}, Probab. Math. Statist.
\textbf{19} (1999), no.~2, 441--452.

\bibitem{RK} J. Jon Ryu and Y.-H. Kim,
\emph{An information-theoretic proof of the Kac--Bernstein theorem},
\href{https://arxiv.org/abs/2202.06005}{arXiv:2202.06005}, 2022.

\bibitem{Satomi} T. Satomi,
\emph{Continuous solutions of the complex Kac--Bernstein functional
equation on the integers and the real numbers},
\href{https://arxiv.org/abs/2607.24033}{arXiv:2607.24033}, 2026.
\end{thebibliography}
\end{document}